\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=26mm,vmargin=26mm,includehead,headsep=13pt]{geometry}
\usepackage{amssymb,booktabs}
\usepackage{xcolor}
\definecolor{link}{RGB}{18,68,95}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Gowers norms and integral normal bases in multiquadratic towers},pdfauthor={Shichu Li},
  pdfsubject={Integral Galois modules and additive combinatorics}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\conj}{\mathcal C}
\newcommand{\one}{\mathbf 1}
\newcommand{\un}[2]{\lVert #1\rVert_{U^{#2}}}
\newcommand{\vk}{\Omega_k}
\newcommand{\pk}{P_{n,k}}
\newcommand{\ak}{\alpha_{n,k}}
\newcommand{\qa}{\mathcal Q}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\bias}{bias}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Sha}{Sha}
\title[Integral normal bases and Gowers norms]{Gowers norms and integral normal bases in multiquadratic towers}
\author{Shichu Li}
\date{}
\begin{document}
\begin{abstract}
How often do the conjugates of one point form an integral basis? We study this question for a locally free rank-one lattice over the integral group ring of an elementary abelian $2$-group.
We sample a quotient of order $2^k$ and a twist, equivalently an affine $k$-flat in the character space.
For each fixed $k\ge3$ the limiting lower bound for the proportion of free restrictions is $2^{-b_k}$, where $b_k=\sum_{j=3}^k(j-2)\binom{k}{j}$.
We prove that this bound is sharp and that the largest finite-dimensional deficit has order $2^{-n}$ in ambient dimension $n$.
Convergence to the bound forces equidistribution of the marked restriction classes, uniformly even when the twist is fixed.
We characterize attainment by Gowers norms of phases attached to primitive eigenvectors.
A construction from Legendre symbols attains the bound in degree eight and gives $1/32$ in degree sixteen, twice the lower bound.
We give conditional applications to a genus-two Jacobian and leave the distribution of its primitive points open.
\end{abstract}
\maketitle

\section{The distribution problem}\label{sec:intro}
Let $A$ be an abelian variety over a number field $K$ and let $F/K$ be
multiquadratic. If the conjugates of a point form a $\Z$-basis of the
Mordell--Weil lattice, then each quadratic twist indexed by a character
of $\Gal(F/K)$ has rank one over $K$. The converse raises an integral
question. Adding the primitive vectors on the character lines and
dividing by the degree gives a rational candidate for a normal generator,
but this division can take us outside the lattice.

For an individual extension, a dyadic membership test and the associated
normal generator are described in \cite[Proposition~27.3 and
Corollary~27.5]{O}. We ask a distribution question. Inside a large
extension, how often does this test succeed on a subextension of given
degree, if we also vary the quadratic twist? We work with the underlying
lattices. This separates the counting argument from the arithmetic
hypotheses needed to apply it.

\subsection{Sampling a quotient and a twist}
Let $G=G_n\simeq(\Z/2)^n$ and write $V=V_n=\widehat G$ additively, so
$(a+x)(g)=a(g)x(g)$. Let $M$ be a finite free abelian group with
$G$-action, satisfying
\begin{equation}\label{lf}
 M\otimes\Z_\ell\simeq\Z_\ell[G]\quad
 \text{as $\Z_\ell[G]$-modules for every prime $\ell$.}
\end{equation}
For $W\le V$ of dimension $k$ and $a\in V$, let $H=W^\perp$ and
$\Gamma=G/H$. The lattice attached to the flat $a+W$ is
\begin{equation}\label{res}
 M_{a,W}=\{m\in M: hm=a(h)m\text{ for all }h\in H\},
 \qquad (gH)*m=a(g)gm .
\end{equation}
The action is well defined. Replacing $a$ by $a+w$ for $w\in W$ changes
each orbit vector by a sign, preserving freeness over $\Z[\Gamma]$.
An integral normal basis means the orbit of one vector is a $\Z$-basis,
or equivalently this module is free of rank one.

Write $\pk$ for the probability of freeness on a uniform affine $k$-flat.
We may take $W$ uniformly and then $a$ independently and uniformly,
since all directions have $2^{n-k}$ cosets. Fixing $a$ and averaging
only over $W$ gives $P^a_{n,k}$. When $M=A(F)$ is torsion-free,
\eqref{res} identifies with $A^a(F^H)$, where the twist uses $[-1]$.
In particular $a=0$ keeps the original variety. Indeed, under the
twisting isomorphism over $F$, the twisted Galois action is multiplication
by $a(g)$ followed by $g$, and taking $H$-invariants gives \eqref{res}.

\subsection{Results}
Put
\[
 \D_k=\bigoplus_{\substack{S\subseteq\{1,\ldots,k\}\\ |S|\ge3}}
       \Z/2^{|S|-2}\Z,\qquad
 D_k=|\D_k|=2^{b_k},\qquad b_k=\sum_{j=3}^k(j-2)\binom{k}{j}.
\]
For $k\le2$ all restrictions are free. Already in the next two degrees
the proportions can behave quite differently.
\begin{main}\label{main:bound}
For fixed $k\ge3$, every sequence satisfying \eqref{lf} has
$\liminf_{n\to\infty}\pk\ge D_k^{-1}$. One compatible sequence attains
equality as a limit for all fixed $k$ at once. For $n\ge k\ge3$, if
$P_{\min}(n,k)$ denotes the minimum over all such lattices at level $n$, then
\begin{equation}\label{deficit}
 \frac{1}{2^n-1}\ \le\ 1-D_k P_{\min}(n,k)\
 \le\sum_{j=3}^k\frac{2^{k-j}(D_j/D_{j-1}-1)}{2^{n-j+1}-1}.
\end{equation}
\end{main}
Compatibility means that the invariants under the kernel of each
projection $G_{n+1}\to G_n$ recover the preceding lattice. The bounds
in \eqref{deficit} give the exact order of the deficit for fixed $k$.

Fix one isomorphism $T$ at $2$ in \eqref{lf}. Write the image of a
suitably signed primitive generator of the $x$-eigenline as
$5^{t(x)}\sum_g x(g)g$, with $t(x)\in\Z_2$. For $q=2^{k-2}$ write
$e_q(u)=\exp(2\pi i (u\bmod q)/q)$. We use uniformly normalized Gowers
norms as in \eqref{gowers}. Define
\[
 \delta_{n,k}=\max_{1\le r<q}\un{e_q(rt)}{k},\qquad
 \ak=\prod_{i=0}^{k-1}(1-2^{i-n}).
\]
An ordered basis of $W$ and the choice of $a$ give a marked restriction.
Its class in $\D_k$ is defined in \eqref{class} below.

\begin{main}\label{main:dist}
For fixed $k\ge3$, the following are equivalent as $n\to\infty$.
\begin{enumerate}
\item[\rm(i)] $\pk\to D_k^{-1}$.
\item[\rm(ii)] $\delta_{n,k}\to0$.
\item[\rm(iii)] The marked classes for a uniform affine injection
$\F_2^k\to V_n$ become uniformly distributed on $\D_k$.
\item[\rm(iv)] The same holds with the image $a$ of zero prescribed,
uniformly in $a\in V_n$.
\end{enumerate}
In degree eight, with $f=(-1)^t$, one has the exact identity
\begin{equation}\label{octic}
 P_{n,3}=1-\frac{1-\un f3^8}{2\alpha_{n,3}}.
\end{equation}
\end{main}

The key point in Theorem~\ref{main:dist} is that \emph{one} class
controls the whole distribution. Allow dependent directions temporarily.
For every fixed target class, two parallel faces of a random cube give
an inner product. Cauchy--Schwarz replaces the two targets by two
copies of the same face. Repeating this operation shows that the free
class is a mode. Its excess above the uniform mass therefore bounds
every nontrivial Fourier coefficient.

\begin{main}\label{main:graph}
There is a deterministic compatible sequence of lattices for which the
marked classes converge, uniformly in the starting point, to the
uniform law on $\D_k[2]=\{z:2z=0\}$ for each fixed $k\ge3$. Its
construction uses the Legendre symbols of the primes
$p\equiv1\pmod8$ for which $X^5+X^3+X^2+X+1$ is irreducible modulo $p$,
taken in increasing order. In particular
\[
 \lim_{n\to\infty}P_{n,k}=2^{-m_k},\qquad
 m_k=\sum_{j=3}^k\binom{k}{j}.
\]
\end{main}
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Quotient order & $4$ & $8$ & $16$ & $32$ & $64$\\
\midrule
Universal limiting lower bound & $1$ & $1/2$ & $1/64$ & $2^{-23}$ & $2^{-72}$\\
Limit in Theorem~\ref{main:graph} & $1$ & $1/2$ & $1/32$ & $2^{-16}$ & $2^{-42}$\\
\bottomrule
\end{tabular}
\end{center}
Thus the octic limit alone does not force the degree-sixteen limit in
the class of lattices \eqref{lf}. The primes are those of the Jacobian in
\cite[\S28]{O}. The lattice of Theorem~\ref{main:graph} is a comparison
example. Section~\ref{sec:arithmetic} identifies the additional data
needed to transfer conclusions to the point lattice.

\section{Primitive eigenvectors and the integral obstruction}\label{sec:lattice}
\subsection{A single choice at two}
The eigensublattice $M_x$ is the kernel of the integral equations
$gm=x(g)m$ for $g\in G$. Taking this kernel commutes with completion,
by flatness. In the regular module the coefficients are all determined
by the identity coefficient, so its eigenline is generated by
$N_x=\sum_g x(g)g$. Thus $M_x$ has rank one and is saturated in $M$.
For a fixed $T$ there is a unique choice of sign of its generator $Q_x$
for which
\begin{equation}\label{coord}
 T(Q_x)=u_x N_x,\qquad u_x\in1+4\Z_2,\qquad u_x=5^{t(x)} .
\end{equation}
Indeed the two generators give opposite odd units. Successive squaring
gives $v_2(5^{2^j}-1)=j+2$, since the other factor at each step is
$2\bmod 4$. Hence powers of $5$ parametrize $1+4\Z_2$ uniquely by
passage to the inverse limit. In particular $(-1)^{t(x)}=(-1)^{(u_x-1)/4}$.
Replacing a primitive vector by five times itself reverses this sign.

\begin{proposition}\label{prop:generator}
The lattice $M_{a,W}$ is locally free of rank one. Its normal generator,
if one exists, is unique up to sign and translation by $\Gamma$. One
such generator exists if and only if
\begin{equation}\label{integral}
 2^{-k}\sum_{x\in W}u_{a+x}x(s)\in\Z_2\qquad(s\in\Gamma).
\end{equation}
In that case one can take $R_0=2^{-k}\sum_{x\in W} Q_{a+x}$.
\end{proposition}
\begin{proof}
We include the affine version of the argument in
\cite[pp.~170--171]{O}. At each prime first twist the group ring by
$g\mapsto a(g)g$. The $H$-invariants now have the coset sums as a basis.
Sending each sum to the corresponding coset identifies this module with
the regular module of $\Gamma$. At two the resulting map $T'$ sends
$Q_{a+x}$ to $u_{a+x}N'_x$, with $N'_x=\sum_{s\in\Gamma}x(s)s$.

The coefficients of $T'(R_0)$ are precisely \eqref{integral}. When
integral, the element is a unit because its augmentation $u_a$ is odd.
Indeed modulo two the augmentation ideal is generated by commuting
square-zero elements $s_i-1$ for generators $s_i$ of $\Gamma$. It is
nilpotent, and invertibility lifts by the determinant of multiplication.
At odd primes the orthogonal idempotents $2^{-k}N'_x$ split the lattice
into its primitive eigenlines, on each of which $R_0$ projects to a unit
multiple of the generator. Integrality and equality of the generated
lattice with $M_{a,W}$ can both be checked at all primes.

Conversely, for a generator $R$ we have $N'_x R=\pm Q_{a+x}$.
Write $b=T'(R)=\sum_s b_s s$, let $c=\sum_s b_s$ and let $s_0$ be the
product of the $s$ with $b_s$ odd. For every $x\in W$,
\[
 x(b)=c-2\sum_{x(s)=-1}b_s\equiv c\,x(s_0)\pmod4 .
\]
Here $c$ is odd. Translating by $s_0$ and choosing one overall sign
makes all evaluations $1\bmod4$. This makes every sign in
$N'_xR=\pm Q_{a+x}$ positive. Summing and using
$\sum_x N'_x=2^k\cdot1$ gives $R_0$ after the change.
\end{proof}

\subsection{An additive class}
Put $\Omega_j=\F_2^j$, viewed also as the Boolean cube, and $[j]=\{1,\dots,j\}$.
A function $w:\Omega_j\to\Z_2$ has a unique multilinear expansion
$w(X)=\sum_{S\subseteq[j]}c_S(w)X_S$ with $X_S=\prod_{i\in S}X_i$.
Evaluation at indicator vectors and inclusion--exclusion give
\begin{equation}\label{class}
 c_S(w)=\sum_{I\subseteq S}(-1)^{|S|-|I|}w(\one_I),\qquad
 [w]=\big(c_S(w)\bmod 2^{|S|-2}\big)_{|S|\ge3}\in\D_j .
\end{equation}
Write $\B_j$ for the kernel of this surjective homomorphism.

\begin{lemma}\label{lift}
All normalized Fourier coefficients of $5^w$ on $\Omega_j$ are in
$\Z_2$ if and only if $w\in\B_j$. Every affine pullback takes the
kernel in the target dimension into the kernel in the source dimension.
\end{lemma}
\begin{proof}
A table $v$ is an integral linear combination over $\Z_2$ of characters
exactly when $2^{|S|}\mid c_S(v)$ for every $S$. Expand the characters
as products of $1-2X_i$ in one direction and use $2X_i=1-(-1)^{X_i}$
in the other. These tables form a ring. If all values are odd, the
reciprocal also lies in the ring by the augmentation criterion in
Proposition~\ref{prop:generator}. Now
\[
 5^w=\prod_S \big(1+(5^{c_S(w)}-1)X_S\big).
\]
A factor belongs to the ring exactly when
$2^{|S|}\mid 5^{c_S(w)}-1$. By the valuation calculation in
\eqref{coord}, these conditions together are $[w]=0$.

For necessity, remove the constant unit and process the other factors
in order of increasing $|S|$. In the remaining product the coefficient
of $X_S$ is $5^{c_S(w)}-1$ because all proper subsets of $S$ have been
removed and $X_I X_J=X_{I\cup J}$. Thus this factor belongs to the ring
and can be divided out. Finally, affine substitution sends each character
to a signed character, which proves the assertion about pullbacks.
\end{proof}

For $L(X)=a+\sum_i X_i h_i$ with $h$ an ordered basis of $W$, the marked
class is $[t\circ L]$. Proposition~\ref{prop:generator} and
Lemma~\ref{lift} identify its vanishing with freeness.
A change of $T$ multiplies by a group-ring unit. As in the proof of
Proposition~\ref{prop:generator}, one signed translate of this unit has
all its evaluations $1\bmod4$. These evaluations are exactly the ratios
of the new normalized $u_x$ to the old ones. Hence the change in $t$
lies in $\B_n$. The marked class and each cube product defining
$\delta_{n,k}$ are unchanged, even for dependent directions.

For context, the class group of an integral group ring of a finite
abelian group was studied by Fr\"ohlich \cite[p.~51]{Fr}. Here we need
coordinates compatible with every affine substitution. Indeed, for
fixed $G$ the class $[t]$ determines the isomorphism type of $M$.
If two classes agree, the rational map sending corresponding $Q_x$ to
each other is an isomorphism at every odd prime. At two its multiplier
has evaluations $5^{t'(x)-t(x)}$ and is an integral unit by
Lemma~\ref{lift}. The map and its inverse are therefore integral.
Conversely an isomorphism transports the choice of $T$.

\begin{lemma}[Realization]\label{real}
Every table $t:V_n\to\Z_2$ occurs. Restrictions of a single table on
$\bigcup_n V_n=\bigoplus_{i\ge1}\F_2$ yield compatible lattices.
\end{lemma}
\begin{proof}
Use the diagonal action through the characters and put
\[
 M_n(t)=\left\{y\in\Z[1/2]^{V_n}:
         \sum_x y_x 5^{t(x)}N_x\in\Z_2[G_n]\right\}.
\]
This contains $\Z^{V_n}$ and is contained in $2^{-n}\Z^{V_n}$, as
evaluation at $x$ shows. At two the completion is the full preimage
of the group ring under the displayed linear map over $\Q_2$. Indeed
membership is constant modulo $\Z_2^{V_n}$ and each admissible coset
has a representative in $2^{-n}\Z^{V_n}$. Orthogonality makes the map
an isomorphism over $\Q_2$. At odd primes the coordinate lattice is
the split regular module. The primitive vectors are the coordinate
vectors, since a single supported coordinate must be integral also at
two. In the next layer, taking invariants sets the new coordinates to
zero and repeats every old coefficient twice. The integrality condition
is unchanged.
\end{proof}

\section{Why the free class is most frequent on cubes}\label{sec:mode}
Let $a,h_1,\ldots,h_k$ be independent uniform elements of $V_n$, and
put $L(\omega)=a+\omega\cdot h$. We allow linear dependencies among
the $h_i$. Write $\mu_k(z)=\Pr([t\circ L]=z)$ and $p_k=\mu_k(0)$.
The probability of linearly independent directions is $\ak$, by
counting the $2^i$ forbidden choices after $i$ independent vectors.
Conditioning on this event gives the affine injections and changes
the probability of any event by at most
\begin{equation}\label{error}
 1-\ak\le (2^k-1)2^{-n}.
\end{equation}

\begin{lemma}[Gluing parallel faces]\label{glue}
For $d=k-1$ and $w\in\B_d$ set
\[
 \lambda(w)=\left(2^{2-|S|}c_S(w)\bmod2\right)_{S\subseteq[d],\ |S|\ge2}.
\]
A table on $\Omega_k$ belongs to $\B_k$ exactly when its two parallel
faces belong to $\B_d$ and have equal labels $\lambda$ in matching
coordinates. The label of a face in $\B_d$ is unchanged by translation
in that face.
\end{lemma}
\begin{proof}
Write the table as $w_0+X_k(w_1-w_0)$. The new congruences are
$2^{|S|-1}\mid c_S(w_1)-c_S(w_0)$ for $|S|\ge2$. Together with
$w_0\in\B_d$ these give the assertion in both directions. Flipping
$X_i$ to $1-X_i$ negates coefficients involving $i$ and adds
$c_{S\cup\{i\}}$ to $c_S$ when $i\notin S$. Neither operation changes
the indicated bits.
\end{proof}

\begin{proposition}\label{mode}
For every $z\in\D_k$, $\mu_k(z)\le p_k$. Consequently
\begin{equation}\label{rough}
 p_k\ge D_k^{-1},\qquad
 \pk\ge 1-\frac{1-D_k^{-1}}{\ak}.
\end{equation}
\end{proposition}
\begin{proof}
Choose $b$ with $[b]=z$ and denote
$\Pr(t\circ L-b\in\B_k)$ by $A(b)$. Split $b$ into $b_0,b_1$ along
one coordinate and let $b^{(i)}$ repeat face $b_i$ twice.
Fix the other directions $h'$. For a random starting point let
$Q_i(h',\gamma)$ be the probability that the corresponding face minus
$b_i$ belongs to $\B_{k-1}$ with label $\gamma$. The two starting
points $a,a+h_k$ are independent and uniform. By Lemma~\ref{glue},
\[
 A(b)=\E_{h'}\sum_\gamma Q_0 Q_1,\qquad
 A(b^{(i)})=\E_{h'}\sum_\gamma Q_i^2 .
\]
Thus $A(b)^2\le A(b^{(0)})A(b^{(1)})$. Repeating the better face removes
a coordinate without decreasing the probability and preserves every
previously removed coordinate's absence. The final constant table has
class zero. This proves the mode claim. Sum over $z$ and use
$p_k\le\ak\pk+1-\ak$ to obtain \eqref{rough}.
\end{proof}

The qualification about cubes matters. For $n=k=3$ take $t$ supported
at zero with value one. Every injection gives the nonzero class.
A map with dependent directions repeats every image point evenly, so
its class vanishes. The mode statement can fail after conditioning.

\subsection{The Fourier bounds}
For $g:V_n\to\C$ let $\conj$ denote complex conjugation and set
\begin{equation}\label{gowers}
 \un gk^{2^k}=\E_{a,h}\prod_{\omega\in\vk}
   \conj^{|\omega|}g(a+\omega\cdot h),
 \qquad |\omega|=\sum_i\omega_i .
\end{equation}
The average is nonnegative, since for fixed $h'$ the last split gives
a squared modulus. The same split for different vertex functions,
followed by Cauchy--Schwarz in $h'$, bounds the modulus of the mixed
average by the geometric mean of those obtained by repeating each face.
Iteration in all coordinates gives
\begin{equation}\label{gcs}
 \left|\E_{a,h}\prod_\omega\conj^{|\omega|}g_\omega(L\omega)\right|
 \le\prod_\omega\un{g_\omega}{k}.
\end{equation}
In particular $|\E g|\le\un gk$. Putting $g$ on one face of a
$(k+1)$-cube and $1$ on the other gives $\un gk\le\un g{k+1}$.

\begin{proposition}\label{bounds}
For $n\ge k\ge3$,
\begin{equation}\label{both}
 \delta_{n,k}^{2^k}\le D_k p_k-1\le (D_k-1)\delta_{n,k}^8 .
\end{equation}
Moreover $\max_z|\mu_k(z)-D_k^{-1}|\le(1-D_k^{-1})\delta_{n,k}^8$.
\end{proposition}
\begin{proof}
For any nontrivial character $\psi$ of $\D_k$, Proposition~\ref{mode}
gives
\begin{equation}\label{hat}
 |\widehat\mu_k(\psi)|=
 \left|\sum_z(\mu_k(z)-p_k)\psi(z)\right|\le D_kp_k-1 .
\end{equation}
Taking $\psi([w])=e_q((-1)^k r c_{[k]}(w))$ gives the left side of
\eqref{both} by \eqref{gowers} and \eqref{class}.

Conversely, pull $\psi$ back along the surjection from tables modulo
$q$ to $\D_k$ and write it as $e_q(\sum_\omega r_\omega w(\omega))$.
At least eight coefficients are nonzero. Indeed divide integer
representatives by their largest common power of two and let $B$
be the nonempty set of odd positions. Every monomial of degree at
most two belongs to the kernel, so its sum over $B$ is zero modulo two.
In general a nonempty set annihilating all monomials of degree at most
$s$ has size at least $2^{s+1}$. For $s=0$ its size is even. Otherwise
cut at a nonconstant coordinate and multiply test monomials of degree
at most $s-1$ by either half's indicator. Both halves satisfy the
inductive hypothesis. Taking $s=2$ proves the claim.

Use \eqref{gcs} with $g_\omega=e_q((-1)^{|\omega|}r_\omega t)$.
Each nonzero frequency costs at most $\delta_{n,k}$, so the transform
has modulus at most $\delta_{n,k}^8$. Fourier inversion gives both
remaining assertions.
\end{proof}

\subsection{Prescribing the twist}
For fixed $a$, functions bounded by one in modulus, and $\eta\ne0$,
\begin{equation}\label{pin}
 \left|\E_h\prod_{\omega\in\vk} g_\omega(a+\omega\cdot h)\right|
 \le\un{g_\eta}{k}.
\end{equation}
To see this, change the direction variables by an invertible binary
matrix so that $\eta$ becomes the all-ones vector. Each other factor
omits at least one $h_i$. Assign it to one such index and collect
the factors as $B_i(h_{\ne i})$. Average first in $h_1$, then use
Cauchy--Schwarz in the other variables to remove $B_1$. Expanding
the square duplicates $h_1$, with a conjugated second copy. Both copies
of $B_2$ still omit $h_2$. Repeating for every $i$ bounds the $2^k$-th
power of the left side by
\[
 \E_{h_i^0,h_i^1}\prod_{\omega\in\vk}\conj^{|\omega|}
 g_\eta\left(a+\sum_i h_i^{\omega_i}\right).
\]
The differences $h_i^1-h_i^0$ are independent and uniform, independent
also of the uniform starting point $a+\sum_i h_i^0$. This proves
\eqref{pin}.

\begin{proof}[Proof of Theorem~\ref{main:dist}]
By \eqref{error} and \eqref{both}, (i) implies (ii). In the preceding
character expansion at least one nonzero frequency occurs off the
origin. By \eqref{pin}, inversion and conditioning, the probability of
each marked class at any prescribed $a$ differs from $D_k^{-1}$ by at most
\[
 1-\ak+(1-D_k^{-1})\delta_{n,k}.
\]
This proves (iv) from (ii). Averaging over $a$ gives (iii), and taking
the zero class gives (i).

When $k=3$ the only test is the parity of the sum of the eight entries
of $t$. Thus on injections the product of the eight signs has average
$2P_{n,3}-1$. Otherwise every point in the image occurs evenly and
the product is one. Hence
$\un f3^8=1-\alpha_{n,3}+\alpha_{n,3}(2P_{n,3}-1)$, giving
\eqref{octic}.
\end{proof}

\begin{corollary}[Varying twists over a fixed subfield]\label{variance}
For a direction $W$, let $\rho(W)$ be the fraction of its cosets
giving free restrictions. If $3\le k<n$, then
\[
 \E_{\dim W=k}(\rho(W)-D_k^{-1})^2
 \le \frac{1-D_k^{-1}}{\ak}(D_{k+1}p_{k+1}-1).
\]
In particular, attainment in dimension $k+1$ gives concentration
about $D_k^{-1}$ over the choice of $W$.
\end{corollary}
\begin{proof}
For fixed $h$ write $\nu_h$ for the distribution of the class as $a$
varies. For $\psi\ne1$ on $\D_k$, the function
$\Psi([w])=\psi([w_0])\overline{\psi([w_1])}$ on the two faces of
a $(k+1)$-cube is a character by Lemma~\ref{lift}. It is nontrivial
since the first face can be arbitrary with the second zero. Independence
of the starting points gives
$\E_h|\widehat\nu_h(\psi)|^2=\widehat\mu_{k+1}(\Psi)$.
By Parseval and \eqref{hat},
\[
 \E_h\sum_z|\nu_h(z)-D_k^{-1}|^2
 \le (1-D_k^{-1})(D_{k+1}p_{k+1}-1).
\]
Retain only $z=0$ and linearly independent directions on the left. For these
directions $\nu_h(0)=\rho(W)$. The final claim follows from \eqref{error}.
\end{proof}

\section{The optimal order of the finite deficit}\label{sec:finite}
\subsection{Sampling without replacement}
Write $P_j=P_{n,j}$ and $A_j=D_j/D_{j-1}$.
A $(j-1)$-dimensional face with zero class has
$T_j=2^{2^{j-1}-j}$ possible labels in Lemma~\ref{glue}.
The binomial sum for $b_j$ gives $D_j=T_jD_{j-1}^2$.
Fix a uniform $(j-1)$-dimensional direction with a basis.
Among its $m=2^{n-j+1}$ cosets let $m_\gamma$ count those with
zero class and label $\gamma$. The union of two distinct cosets
drawn without replacement is a uniform affine $j$-flat by affine
symmetry. For the given direction the labels are well defined by
translation invariance. Hence
\begin{equation}\label{rec}
 P_j=\frac{\E\sum_\gamma m_\gamma^2-mP_{j-1}}{m(m-1)}
 \ge \frac{mP_{j-1}^2/T_j-P_{j-1}}{m-1}.
\end{equation}
Here $\E\sum_\gamma m_\gamma=mP_{j-1}$, and we used
Cauchy--Schwarz for the labels and then for the directions.

Put $X_j=D_jP_j$ and $e_j=(1-X_j)_+$. Substituting into \eqref{rec}
gives
\[
 (m-1)(1-X_j)\le A_j-1+(2m-A_j)(1-X_{j-1})-m(1-X_{j-1})^2 .
\]
When $A_j\le2m$ the linear coefficient divided by $m-1$ lies in $[0,2]$.
For $A_j>2m$ the inequality $e_j\le1$ suffices. Thus in all cases
$e_j\le2e_{j-1}+(A_j-1)/(m-1)$. Starting at $e_2=0$ proves the
upper bound in \eqref{deficit}.

\subsection{A negative bias on injections}
Identify $V_n$ with the additive group of $E=\F_{2^n}$ and let
$N=2^n$. For $\xi\in E^\times$ define an alternating $k$-linear form
over $\F_2$ by
\[
 T_\xi(h_1,\ldots,h_k)
  =\Tr_{E/\F_2}\big(\xi\det(h_j^{2^{i-1}})_{1\le i,j\le k}\big).
\]
The determinant is nonzero on independent directions. Otherwise a
nonzero linearized polynomial of degree at most $2^{k-1}$ vanishes
on their $2^k$-element span. Since the trace polynomial is nonzero of
degree less than $N$, trace is onto. Averaging $(-1)^{T_\xi(h)}$ over
$\xi\ne0$ for such $h$ therefore gives $-1/(N-1)$.

Fix a basis of $V_n$. Define the multilinear Boolean polynomial
$H_\xi$ by giving $X_S$ the coefficient $T_\xi$ on the corresponding
basis vectors for $|S|=k$ and setting all other coefficients to zero.
This allows $H_\xi=0$.
The top coefficient of $H_\xi\circ L$ is $T_\xi(h)$ by expanding the
determinant in characteristic two. Choose $p$ uniformly among Boolean
polynomials of degree at most $k-1$. Lift $H_\xi+p$ to a table $b$ of
zeros and ones, and take $t=b+2u$, with the $u(x)$ independent and
uniform modulo $2^{k-3}$, independently of $p$.

On each injection $L$ the restriction of $p$ is uniform among all
polynomials of degree at most $k-1$ on $\Omega_k$, since $L$ has an
affine left inverse. All coefficient parities except the top one are
therefore independent fair bits. Given $b$, the higher bits are uniform
and independent by the invertible change of variables \eqref{class}
applied to $u\circ L$. Thus
\[
 D_k\Pr_{p,u}([t\circ L]=0)=1+(-1)^{T_\xi(h)}.
\]
Average over $\xi\ne0$ and the injections. Some table has
$D_k\pk\le1-1/(N-1)$, and Lemma~\ref{real} realizes it. This proves
the other half of \eqref{deficit}. The choices here may depend on $n,k$.

\subsection{One compatible sequence}
For each $x$ in the countable direct sum of copies of $\F_2$, choose
$t(x)$ independently with fair independent binary digits in $\Z_2$.
On an injection the vertex values are independent, and each nonzero
frequency has mean zero. Consequently
\[
 \E_t\un{e_q(rt)}{k}^{2^k}\le 1-\ak\quad (1\le r<q).
\]
For each $k,r$ the right side is summable in $n$ by \eqref{error}.
Almost surely the nonnegative quantities on the left before expectation
are summable, simultaneously for the countably many pairs $k,r$.
Fix such a table and apply Lemma~\ref{real} and Theorem~\ref{main:dist}.
Together with \eqref{rough} and \eqref{deficit} this completes the
proof of Theorem~\ref{main:bound}.

\section{Octic restrictions in small dimension}\label{sec:small}
There is a sharper way to pass from the averaged proportion to an
individual twist in degree eight.

\begin{proposition}\label{pinned}
For $n\ge3$, let $m=2^{n-2}$ and $L_n=(m-2)/(2(m-1))$. Then
\begin{equation}\label{root}
 (P^a_{n,3}-L_n)^2\le(1-L_n)(P_{n,3}-L_n)
 \quad\text{for every }a.
\end{equation}
Equality is possible for every $n$.
\end{proposition}
\begin{proof}
For a uniform two-dimensional direction $U$, mark each coset $C$
by $c(C)=\prod_{x\in C}f(x)$ and put $s_U=m^{-1}\sum_C c(C)$.
Two distinct cosets give a free union if their signs agree. Ordered
sampling without replacement is uniform on three-flats after taking
the union. If the first coset is $a+U$, the same construction is
uniform on three-flats through $a$ by the transitivity of the affine
stabilizer of $a$. Subtracting the diagonal terms gives
\[
 2P_{n,3}-1=\E_U\frac{ms_U^2-1}{m-1},\qquad
 2P^a_{n,3}-1=\E_U\frac{mc(a+U)s_U-1}{m-1}.
\]
After centering at $L_n$ and dividing by $1-L_n$, the two quantities
$P_{n,3}$ and $P^a_{n,3}$ thus give $\E s_U^2$ and $\E c(a+U)s_U$,
respectively. Apply Cauchy--Schwarz. A single negative sign at $a$
gives $s_U=1-2/m$ and $c(a+U)=-1$ for every $U$, hence equality.
\end{proof}

\begin{theorem}\label{minima}
The exact minimum proportions in dimensions three through six are
\[
\begin{array}{c|rrrr}
 n&3&4&5&6\\ \hline
 \text{number of affine three-flats}&1&30&620&11160\\
 \text{minimum number free}&0&14&300&5400\\
 P_{\min}(n,3)&0&7/15&15/31&15/31 .
\end{array}
\]
For all $n\ge5$ one has $P_{n,3}\ge15/31$.
\end{theorem}
\begin{proof}
Every Boolean table $b=t\bmod2$ is available by Lemma~\ref{real}.
We minimize the fraction of three-flats on which its sum vanishes in
$\F_2$. A single point gives zero in dimension three. For the next
two dimensions set $p=\sum b(x)$ and $s=\sum b(x)x$ over $\F_2$.
These are the top coefficient and the vector whose $i$-th entry is
the sum of the top coefficient and the coefficient missing only $i$.
Thus $p=s=0$ means $\deg b\le n-2$.
If $p=1$, translate by $s$ to make the first moment zero.
With $\delta_y$ denoting a point indicator, the three cases are then
\[
 b=c,\qquad b=c+\delta_0,\qquad
 b=c+\delta_0+\delta_s\quad(s\ne0),\qquad \deg c\le n-2 .
\]
For $n=4$ the part $c$ sums to zero on every three-flat. The respective
fractions are $1,1/2,7/15$, the last being the probability that a
random direction contains $s$.

For $n=5$ the third difference of $c$ is an alternating trilinear form
$T$. Indeed each cubic monomial contributes the determinant of the three
directions in its three coordinates. The sum on any coset of a
three-direction $W$ is therefore the same value $T(W)$ on a basis.
Using a volume form $\Omega$ on $V$, define an alternating bilinear
form on $V^*$ by $T\wedge\lambda\wedge\mu=B(\lambda,\mu)\Omega$.
On a basis $(\lambda,\mu)$ of the annihilator of $W$ one has
$B(\lambda,\mu)=T(W)$, as seen by completing a basis of $W$.
For $\rank B=2r\le4$, counting independent ordered pairs gives
\[
 \Pr(T(W)=1)=\frac{(32-2^{5-2r})16}{31\cdot30}\le\frac{16}{31}.
\]
Indeed $\lambda$ must avoid the radical, after which exactly sixteen
$\mu$ pair to one. Rank four occurs for
$c=X_1X_2X_3+X_1X_4X_5$, giving $15/31$ in the first case.
A single point flips one of the four cosets, giving at least
$3/4-(16/31)/2=61/124$. Two points flip two cosets when $s\notin W$.
When $s\in W$ the flips cancel, and $T(s,\cdot,\cdot)$ descends to
the four-dimensional quotient. The same pair count gives conditional
probability at most $15\cdot8/(15\cdot14)=4/7$ of a nonzero value.
The fraction free is at least $(24/31)/2+(7/31)(3/7)=15/31$.

Sampling a uniform five-flat before a uniform three-flat in it preserves
uniformity, extending the bound to all $n\ge5$. For equality at $n=6$
write $V=\F_4^3$ and $b(x)=\Tr_{\F_4/\F_2}(x_1x_2x_3)$.
Its third difference is $\Tr_{\F_4/\F_2}\det_{\F_4}(h,u,v)$.
For $h\ne0$ averaging the sign over $v$ gives the indicator of
$u\in\F_4 h$. Thus $\un{(-1)^b}3^8=1/64+(63/64)(4/64)=79/1024$,
which gives $15/31$ by \eqref{octic}. The counts follow by dividing
$2^n(2^n-1)(2^n-2)(2^n-4)$ by $8\cdot7\cdot6\cdot4$.
\end{proof}

\section{A comparison lattice from Legendre symbols}\label{sec:graph}
For the rest of the paper fix
\begin{equation}\label{defF}
 F(X)=X^5+X^3+X^2+X+1,\qquad
 p_1<p_2<\cdots,\quad p_i\equiv1\pmod8,\quad F\bmod p_i\text{ irreducible},
\end{equation}
where we take all such primes. On the first $n$ vertices join $i$ to
$j$ if $(p_j/p_i)=-1$. By quadratic reciprocity the adjacency matrix
$(\ell_{ij})$ is symmetric, and we put $\ell_{ii}=0$. Write $d_i$ for
the degree, $L_i(x)=\sum_j\ell_{ij}x_j$ over $\F_2$, and $\eta_i(x)$
for its representative in $\{0,1\}$. Our integer table is
\begin{equation}\label{graph}
 D(x)=\frac12\left(\sum_i(1-x_i)\eta_i(x)-\sum_i d_i x_i\right).
\end{equation}
The numerator is even since the adjacency matrix is alternating modulo
two. The symbol $D$ without a subscript denotes this table, distinct
from the cardinality $D_k$.

\subsection{The surviving bits}
Let $u(I)$ be the number of vertices of $I$ adjacent to every other
vertex of $I$. For $j=|I|\ge3$,
\begin{equation}\label{stars}
 c_I(D)\equiv 2^{j-3}u(I)\pmod{2^{j-2}} .
\end{equation}
In fact $\eta_i=(1-\prod_{j:\ell_{ij}=1}(1-2x_j))/2$. The terms
$\eta_i/2$ contribute multiples of $2^{j-2}$ in degree $j$.
The terms $-x_i\eta_i/2$ contribute $-(-2)^{j-2}/2$ precisely at
the counted vertices. For three vertices the bit is one exactly when
at least two of the possible edges occur.

In particular $2D\in\B_n$. The graph on the first $n$ vertices is
induced by every later graph. Formula~\eqref{stars} therefore gives a
single table on the direct sum of copies of $\F_2$,
\[
 t_*(x)=\sum_{\substack{I\subset\mathbf N\ \mathrm{finite}\\ |I|\ge3}}
                  2^{|I|-3}u(I)x_I ,
\]
whose sum is finite at each $x$ and whose class on $V_n$ agrees with
that of $D$. We realize $t_*$ by Lemma~\ref{real}. All affine classes
are killed by two, by Lemma~\ref{lift}.

For a function on $V_n$ put $\Delta_h w(a)=w(a+h)-w(a)$ and for a
linear form $\lambda$ put $\lambda^{\otimes j}(h)=\prod_{r=1}^j\lambda(h_r)$.
Let $e_i$ denote the $i$-th coordinate form. Define over $\F_2$
\begin{equation}\label{tensor}
 T_j=\sum_i\big((e_i+L_i)^{\otimes j}+e_i^{\otimes j}+L_i^{\otimes j}\big).
\end{equation}
\begin{lemma}\label{differences}
For $j\ge3$ and all starting points and directions,
\[
 \Delta_{h_1}\cdots\Delta_{h_j}D(a)
   \equiv 2^{j-3} T_j(h_1,\ldots,h_j)\pmod{2^{j-2}} .
\]
\end{lemma}
\begin{proof}
Since $2D\in\B_n$, pulling back to a $j$-cube shows divisibility by
$2^{j-3}$, and one more difference gives divisibility by $2^{j-2}$.
These statements hold also for maps from higher-dimensional cubes.
The normalized bit is thus independent of $a$ and multilinear by
$\Delta_{h+h'}=\Delta_h+\Delta_{h'}+\Delta_h\Delta_{h'}$.
It suffices to use coordinate vectors, with $r$ distinct indices in $I$.
By $\Delta_h^2=-2\Delta_h$ the difference at zero is
$(-2)^{j-r}c_I(D)$. Its normalized bit vanishes for $r\le2$ and is
$u(I)\bmod2$ otherwise. In \eqref{tensor} the contributions outside $I$
cancel. For a singleton the terms cancel as well, and for $r\ge2$
the surviving terms count the vertices adjacent to the rest, an even
count when $r=2$.
\end{proof}

\subsection{Disjoint induced paths}
For a multilinear form $T$ let $\bias T=\E_h(-1)^{T(h)}$.
Averaging first in a single variable gives the probability that its
linear functional vanishes. Thus restricting any variable to a subspace
can only increase the bias. Define
\[
 \rho_j=1-14\,\frac{4^j-6\cdot2^j+8}{8^j}
 \quad(j\ge3),\qquad \rho_3=\frac{11}{32},\quad \rho_4=\frac{109}{256}.
\]
\begin{lemma}\label{paths}
Suppose $3r$ vertices induce a disjoint union of $r$ paths of length
two. For every odd $c$ and $j\ge3$,
\begin{equation}\label{rho}
 \un{e_{2^{j-2}}(cD)}{j}^{2^j}=\bias T_j\le \rho_j^r .
\end{equation}
\end{lemma}
\begin{proof}
The equality follows from Lemma~\ref{differences}. Restrict the
directions to vectors supported on the selected vertices. Every term
with an external index $i$ cancels since $e_i$ restricts to zero.
The bias factors across the paths. For a single path with coordinates
$a,b,c'$ and central vertex $b$, the surviving forms in \eqref{tensor}
are $a,b,c',a+b,b+c',a+c',a+b+c'$. Thus $T_j(h)$ counts modulo two
the solutions $\lambda$ of $\lambda(h_i)=1$ for every $i$. A nonempty
solution set is affine, so the count is odd just for a unique solution.

For fixed nonzero $\lambda$ the $h_i$ must lie in its four-point
one-fiber and span the three-dimensional space. This means at least
three distinct points, since any three distinct points there are
independent. There are $4^j-4-\binom42(2^j-2)$ choices. Multiplying
by seven and dividing by $8^j$ gives the probability of one, hence
the claimed bias $0<\rho_j<1$.
\end{proof}

\begin{proposition}\label{many}
For every sufficiently large $n$, the first $n$ vertices contain such
an induced union with $r=\lfloor(\log_2 n)/30\rfloor$.
\end{proposition}
\begin{proof}
We give the field calculation to specify the prime set precisely.
Modulo two, $\gcd(F,X^4-X)=1$, and modulo three
$F=(X^2-X-1)(X^3+X^2-1)$ with both factors irreducible.
The Galois group contains a five-cycle and the cube of a permutation
of type $(2,3)$, a transposition. Its conjugates by the five-cycle give
transpositions along a connected graph, so the group is $S_5$.
The discriminant, computed as $\operatorname{Res}(F,F')$, is the
prime $2297$. The only quadratic subfield of the splitting field is
$\Q(\sqrt{2297})$, and its maximal abelian subfield is the same.
The intersection with $\Q(\zeta_8)$ is therefore trivial.

Take $X=p_n$ and let $\mathcal P_X$ be the primes of \eqref{defF} in
$(X/2,X]$. In the fixed compositum the class of a five-cycle and
the identity has proportion $24/(120\cdot4)=1/20$.
The Chebotarev asymptotic \cite[p.~1039, following (1-1)]{TZ}, at
$X$ and $X/2$, gives $n\sim X/(20\log X)$ and
$|\mathcal P_X|\sim n/2$. For every $\mathcal S\subseteq\mathcal P_X$
the quadratic large sieve in \cite[Theorem~1, (11)]{Liu} gives
\begin{equation}\label{sieve}
 \sum_{p\in\mathcal P_X}
   \left|\sum_{q\in\mathcal S}\left(\frac qp\right)\right|^2
   \ll X^{1+1/20}|\mathcal S| .
\end{equation}
Use both length parameters $X/2$, $\epsilon=1/40$, and the indicator
of $\mathcal S$. The indices are odd and squarefree. The constant is
uniform in the subset.

Partition $\mathcal P_X$ into $3r$ nearly equal candidate sets and
prescribe every edge and nonedge of the desired union. When selecting
$p$ from the current set, require the inner sum in \eqref{sieve} to
have modulus at most $|\mathcal S|/2$ for each future candidate set
$\mathcal S$. We then retain at least a quarter of each such set with
the required symbol, since the sets are disjoint. Every remaining
set has size at least $c_0 4^{-3r}n/\log n\ge n^{3/4}$ for some
$c_0>0$ and large $n$. By \eqref{sieve} at most
$O((\log n)X^{1+1/20}n^{-3/4})=o(n^{3/4})$ choices fail one of
the requirements. Thus each selection is possible. The estimate
applies to every sufficiently large prefix in the original order.
\end{proof}

\subsection{Joint law of the bits}
\begin{proof}[Proof of Theorem~\ref{main:graph}]
By Lemma~\ref{differences} the bit in position $S$ of the class in
$\D_k[2]$ is $T_{|S|}((h_i)_{i\in S})$, with no dependence on $a$.
Take any nontrivial character of this binary group. Its value is the
product of the corresponding signs for a nonempty collection of
subsets. Pick a member $S$ of maximal size $j$ and fix all directions
outside $S$. Every other factor misses a variable indexed by $S$.
Group them according to a missing variable, as in \eqref{pin}. The
same $j$ applications of Cauchy--Schwarz bound the $2^j$-th power
of the conditional average in modulus by
\[
 \E_{h_i^0,h_i^1:\,i\in S}
 (-1)^{\sum_{\omega\in\Omega_j} T_j((h_i^{\omega_i})_{i\in S})}
 =\E_{h_i^0,h_i^1:\,i\in S}(-1)^{T_j((h_i^0+h_i^1)_{i\in S})}
 =\bias T_j ,
\]
where $S$ is ordered increasingly. The middle step is multilinearity.
For $r$ as in Proposition~\ref{many}, every such Fourier coefficient
is bounded by $\max_{3\le j\le k}\rho_j^{r/2^j}$.
Inversion and conditioning bound the error in the probability of
each class in $\D_k[2]$ by
\[
 1-\ak+(1-2^{-m_k})\max_{3\le j\le k}\rho_j^{r/2^j}.
\]
This tends to zero for each fixed $k$. Taking the zero class proves
the asserted limits.
\end{proof}

\section{What remains for the genus-two Jacobian}\label{sec:arithmetic}
Let $C$ be the smooth projective model of $y^2=F(x)$ from
\eqref{defF}, $J=\Jac(C)$, and
\[
 K_n=\Q(\sqrt{p_1},\ldots,\sqrt{p_n}),\qquad
 d_x=\prod_{i=1}^n p_i^{x_i},\qquad G_n=\Gal(K_n/\Q).
\]
Identify $x$ with the character acting on $\sqrt{d_x}$. Distinct primes
have independent square classes. For the applications in this section
we impose the following arithmetic hypothesis at every level used.
\begin{quote}
\textup{(H)} The group $J(K_n)$ is torsion-free and satisfies
\eqref{lf} for $G_n$.
\end{quote}
This is the lattice assertion in \cite[Theorem~28.1]{O}. The argument
there uses Theorem~27.2, whose lower bound for the ranks invokes
finiteness of Tate--Shafarevich groups on p.~169. We keep (H) explicit
and do not require any such finiteness assertion in
Theorems~\ref{main:bound}--\ref{main:graph}. Under (H), the lattice
on a flat is $J^a(K_n^{W^\perp})$, and $t$ in \eqref{coord} now comes
from the actual primitive points. Two questions for this ordered tower
are
\begin{align*}
 \mathrm{(A)}&\qquad \un{(-1)^t}{3}\longrightarrow0,\\
 \mathrm{(B)}&\qquad \pk\longrightarrow 2^{-b_k}\quad
                      \text{for every fixed }k .
\end{align*}
By Theorem~\ref{main:dist}, (A) is the octic part of (B). If (B)
holds, it also gives the same limits with any prescribed twists, even
ones depending on $n$.

\subsection{Separating the graph from the primitive points}
Set $R=D-t$, $\pi=(-1)^D$ and $v=(-1)^R$. All three use the same prefix
of primes. Define
\[
 \mathcal M(g)=\max_{Q\in\qa_2(V_n)}
        \left|\E_x g(x)(-1)^{Q(x)}\right|
\]
where $\qa_2(V_n)$ consists of Boolean polynomials of degree at most
two. For functions bounded by one, $\mathcal M(g)\le\un g3$ by
\eqref{gcs} and the vanishing of third differences of $Q$.
Conversely, if $\un g3\ge\epsilon>0$ on a subsequence, take
$K>\max(2,1/\epsilon)$ in the inverse theorem over $\F_2$
\cite[Theorem~1.7]{GT}. The correlation on that subsequence is bounded
below by a positive constant depending only on $\epsilon$.
The maximizing quadratic may vary with $n$.

\begin{proposition}\label{residual}
Under (H), question \textup{(A)} is equivalent to
$\mathcal M(\pi\one_{\{v=-1\}})\to0$. For each fixed $k\ge3$ the
limit in \textup{(B)} is equivalent to the two conditions
\begin{align}
 \max_{\substack{1\le c<q\\c\ {\rm odd}}}
   \un{e_q(c(D-R))}{k}&\longrightarrow0,\label{odd}\\
 \max_{1\le d<q/2}\un{e_{q/2}(dR)}{k}&\longrightarrow0 ,\label{even}
\end{align}
with an empty condition omitted. For all $k$ together, \textup{(B)}
is equivalent to
\begin{equation}\label{all}
 \max_{1\le c<2^{k-2}}\un{e_{2^{k-2}}(cR)}{k}\longrightarrow0
 \qquad\text{for every fixed }k\ge3.
\end{equation}
\end{proposition}
\begin{proof}
Since $f=\pi v=\pi-2\pi\one_{\{v=-1\}}$, the difference between
$\mathcal M(f)$ and $2\mathcal M(\pi\one_{\{v=-1\}})$ in absolute
value is at most $\mathcal M(\pi)$. This tends to zero by
\eqref{rho} and Proposition~\ref{many}. Apply the inverse theorem as
above. The even frequencies in Theorem~\ref{main:dist} lose $D$
because its $k$-th differences are divisible by $q/2$, giving
\eqref{odd}--\eqref{even}. Finally, the $(k+1)$-st differences of $D$
are divisible by $q$. Thus for every $c$,
\[
 \un{e_q(ct)}{k+1}=\un{e_q(cR)}{k+1}.
\]
The frequency $c$ at modulus $q$ is $2c$ at modulus $2q$.
By monotonicity either all-order criterion implies the other, using
order $k+1$ to bound order $k$.
\end{proof}

In particular the degree-sixteen limit needs both $\un v4\to0$ and
$\un{i^{D-R}}4\to0$. The estimate for $\pi$ by itself supplies
neither of these estimates for the point lattice.

\subsection{A conditional reading in terms of group orders}
Suppose the groups $\Sha(J^{x}/\Q)$ are finite of odd square order
$s_x^2$, where $s_x>0$. Define $\beta(x)\in\Z_2$ by
$5^{\beta(x)}=\pm s_x$ with the sign chosen to give $1\bmod4$.
For a given order $k$ consider the additional comparison hypothesis
\begin{equation}\label{bridge}
  [(t+\beta-D)\circ L]=0
 \quad\text{for every affine }L:\Omega_k\to V_n .
\end{equation}
This is a comparison of primitive eigenvectors with group orders.
It is an extra arithmetic input. We do not deduce it from (H) or the
ordinary character-by-character leading term formula.

Under \eqref{bridge}, $R$ can be replaced by $\beta$ in
\eqref{odd}--\eqref{even} since the top coefficient of their
difference is divisible by $q$ on every cube. Under these comparisons
in all fixed orders, the same replacement works in \eqref{all}.
At order three, \eqref{bridge} says that $R-\beta$ modulo two has
degree at most two. Indeed all third differences vanish and hence
so do all higher ones. Multiplication by a quadratic sign preserves
$\mathcal M$. Since $(-1)^{\beta(x)}=(2/s_x)$, the argument for
Proposition~\ref{residual} now gives
\[
 \mathrm{(A)}\quad\Longleftrightarrow\quad
 \max_{\deg Q\le2}\left|\E_x
     \pi(x)(-1)^{Q(x)}\one_{\{s_x\equiv\pm3\bmod8\}}\right|\to0 .
\]
Small $\un\pi3$ alone gives no control on a general indicator.
For example, $\E\pi\to0$, yet
$|\E\pi\one_{\{\pi=-1\}}|=(1-\E\pi)/2\to1/2$.
The required correlation estimate for the actual group orders remains open here.

\subsection{The first eight characters}
The first four primes are $41,97,401,433$. These can be checked by
trial division and testing $\gcd(F,X^{p^2}-X)=1$ for each prime
$p\equiv1\bmod8$ up to $433$, since a reducible quintic has a factor
of degree one or two. The only edges are $12,23,24$, by Euler's
criterion. Formula~\eqref{stars} gives the first values
\[
\begin{array}{c|ccccc}
 S&123&124&134&234&1234\\ \hline
 c_S(D)\bmod 2^{|S|-2}&1&1&0&1&2 .
\end{array}
\]
In particular, on the first three coordinates the graph product is
$-1$. Write $s(d)$ and $f(d)$ using the squarefree twist parameter
$d=d_x$, including $d=1$. Under (H), the entire first octic layer
has an integral normal basis exactly when
\begin{equation}\label{first}
 \prod_{d\in B}f(d)=f(1)f(41)f(97)f(401),\qquad
 B=\{3977,16441,38897,1594777\}.
\end{equation}
With the group-order hypotheses, \eqref{bridge} at $k=3$, and
$s(1)=s(41)=s(97)=s(401)=1$, the equivalent test is
\[
 \prod_{d\in B}s(d)\equiv\pm3\pmod8 .
\]
Indeed the product of the eight primitive signs is the negative of
the product of the eight symbols $(2/s(d))$.

To make explicit the precision required at $401$, let $h_2$ be the
absolute canonical height for twice the theta divisor and $Q_{401}$
a primitive point. Consider the two numerical inputs
\[
 h_2(Q_{401})>168,\qquad
 1405.120865<s(401)^2 h_2(Q_{401})<1505.227342 .
\]
We state these inequalities only as hypotheses for this calculation.
The height enumeration and analytic leading-term computation are
outside the proof here. They would force $s(401)=1$ because the
next possible odd integer is three and $9\cdot168=1512$.
Even this determines no individual value of $f(401)$ from
\eqref{bridge}, which is unchanged by adding a linear term to $t$.
The actual product in \eqref{first}, and questions (A) and (B) for
$J$, remain unresolved here.

\section*{Computations and use of AI}
The ancillary file \texttt{anc/check\_examples.py} uses Python integer
and rational arithmetic to repeat the small flat counts, the prime
and graph computations, and the one-path biases through order six.
The proofs above do not rely on running the script.
OpenAI Codex (GPT-6) was used to organize the research notes, develop and check
arguments, draft the manuscript, check references and write the finite
checks. A separate AI review was used in preparing the submission.
No human verification or formal proof is claimed.

\end{document}